\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,tikz,microtype}
\usepackage[margin=1.17in,headheight=14pt]{geometry}
\usepackage[colorlinks,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Random convex hulls in sections of positive cones},pdfauthor={Mingchang Liu}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}

\DeclareMathOperator{\conv}{conv}

\DeclareMathOperator{\aff}{aff}

\title{Random convex hulls in sections of positive cones}
\author{Mingchang Liu}
\date{}
\subjclass[2020]{Primary 52A22; Secondary 60D05, 15B48, 52A20}
\keywords{Random convex hull, homogeneous cone, positive semidefinite matrix, affine join, shadow system}
\begin{document}
\begin{abstract}
We compare the convex hull of independent uniform points in a cone section
with the corresponding hull in a simplex. For a homogeneous cone, its
exponentially weighted volume law has a Cram\'er transform whose value at a uniform base point scaled by \(d+1\) has the simplex distribution plus an independent compound Poisson variable. When a fixed proportion of the
dimension belongs to nonisolated blocks, this gives strict comparison of
expected volume for every sample size \(N\ge d+1\) in sufficiently high dimension \(d\).
A second proof treats positive semidefinite matrices with prescribed
zeros off a forest. It compares every volume moment
of order at least one in every dimension, strictly when the forest has an edge.
\end{abstract}
\maketitle
\section{Two comparisons for matrix sections}
Let \(X_1,\ldots,X_N\) be independent points, uniform with respect to
volume on the trace-one positive semidefinite \(r\times r\) Hermitian
matrices. How much of this set do their convex combinations occupy?
The set is a convex body of real dimension \(d=r^2-1\). For a convex
body \(K\), compact with interior relative to its affine span, put
\[
     C_K(N)=\E\frac{|\conv(X_1,\ldots,X_N)|}{|K|},
     \qquad
     C_{K,k}(N)=\E\left(\frac{|\conv(X_1,\ldots,X_N)|}{|K|}\right)^k
\]
for independent uniform \(X_i\) in \(K\). Here volume is taken in the
affine span of \(K\), with a point assigned zero-dimensional volume one.
Both quantities are affine invariant. The generalized Sylvester
problem asks whether the simplex \(\Delta_d\) maximizes \(C_K(N)\)
among all \(d\)-dimensional bodies. Giannopoulos \cite{Giannopoulos}
proved this in the plane for every \(N\ge3\). Dalla and Larman
\cite{DL} treated polytopes with at most \(d+2\) vertices.
B\'ar\'any and Buchta \cite[Theorem~1 and (1.2)]{BB} give the
comparison for each fixed body once \(N\) is sufficiently large.
In high dimension Frieze, Pegden and Tkocz \cite{FPT} study the
sample sizes needed to capture a substantial fraction of the volume
of a simplex. Here the comparison with the simplex will hold at
every sample size for two classes of cone sections.

A proper cone is a full-dimensional open convex cone whose closure
contains no line. It is homogeneous if its linear automorphisms act
transitively on the interior. By a base we mean its closed section
at height one for a linear functional strictly positive on the
closed cone away from the origin.
\begin{theorem}\label{thm:homintro}
Let \(K\) be a base of a proper homogeneous cone of dimension \(d+1\).
In a triangular realization let \(a\) count the diagonal indices
whose off-diagonal spaces all vanish, and put \(M=d+1-a\).
For every \(\delta>0\) there is a \(d_0(\delta)\) such that if
\(d\ge d_0(\delta)\) and \(M\ge\delta d\), then
\[
             C_K(N)<C_{\Delta_d}(N)\qquad(\text{integers }N\ge d+1).
\]
For \(0<s<1\), let \(B_s(K)\) consist of the barycentres of all
submeasures of mass \(s\) of the uniform probability measure on
\(K\). Under the same hypotheses,
\[
           |B_s(K)|/|K|<|B_s(\Delta_d)|/|\Delta_d|
                 \qquad(0<s<1).
\]
\end{theorem}
Each of the \(a\) isolated diagonal indices gives a ray factor;
the remaining cone has dimension \(M\). The positive definite real
symmetric and complex Hermitian cones have no isolated ray factors
for \(r\ge2\). Their trace-one bases have dimensions \(r(r+1)/2-1\)
and \(r^2-1\), respectively, so the theorem applies to both for all
sufficiently large \(r\). At \(r=2\) the bases are affinely a disk
and a three-dimensional ball. Groemer \cite{Groemer} showed that
ellipsoids minimize \(C_K(N)\) among convex bodies of fixed
dimension. This already compares these low-rank examples, and
individual balls, with the simplex.

\begin{theorem}\label{thm:forestintro}
Let \(G\) be a forest on \(r\ge1\) vertices. Let \(K\) be a base of
the cone of real symmetric or complex Hermitian positive semidefinite
\(r\times r\) matrices with \(X_{ij}=0\) whenever \(i\ne j\) and
\(\{i,j\}\) is not an edge of \(G\), at any strictly positive height.
Write \(d=\dim K\). Then
\[
       C_{K,k}(N)\le C_{\Delta_d,k}(N)
                   \qquad(k\ge1,\ N\ge d+1)
\]
for real \(k\) and integer \(N\). If \(G\) has an edge the
inequality is strict. For an edgeless forest \(K\) is a simplex.
\end{theorem}
For \(e\) edges, \(d=r-1+e\) over \(\R\) and \(d=r-1+2e\) over
\(\mathbb C\). Among real forest models the homogeneous graphs of
Letac and Massam \cite[Theorem~2.2]{LM} are exactly those whose
components are stars or isolated vertices: a tree contains an
induced path on four vertices precisely when its diameter is at
least three. The forest theorem also applies to longer paths.
Its proof removes a leaf, reduces the matrix size and deforms an
attached ellipsoid to a simplex. The deformation acts directly on
random hulls, which is what allows higher moments.

The proof of Theorem~\ref{thm:homintro} compares two ways of assigning a
size to a point on the base. The bodies \(B_s(K)\) are the zonoid
trimmed regions of Koshevoy and Mosler \cite{KM}. Their volumes
determine \(C_K(N)\) by a beta integral. The exponential rate for the cone measure to have a
specified mean can be computed in triangular coordinates.
Theorem~\ref{thm:homogeneous-increment} identifies its distribution
as the simplex cost plus a nonnegative independent increment.
At very small retained mass this increment pays for the difference
between the exponential rate and the actual body of means. At larger
masses it gives a dimension-independent factor below the simplex
isotropic constant. The general simplex bound on this constant
is due to OpenAI \cite{entropy}; here the quantitative gap allows
a Gaussian estimate for the mean bodies to finish the comparison.
Sections~\ref{sec:products} and~\ref{sec:balls} apply this argument
using upper bounds on \(e^{-F_K}\), where \(F_K\) denotes the exponential rate.
Section~\ref{sec:necessity} records the moment conditions any general
solution of the Sylvester problem would have to satisfy.

\section{Trimmed means and exponential tilting}\label{sec:retention}
For a convex body $K$ of dimension $d$ in an affine hyperplane $H=1$,
let $U$ be uniform in $K$. For $0<s<1$ put
\[
 D_s=\{\mathbb E[Uf(U)]:0\le f\le1,\ \mathbb E f=s\},\qquad
 B_s=D_s/s,\qquad P_K(s)=|B_s|/|K|.
\]
The slice of the lift zonoid at mass $s$ gives $D_s$. Dividing by $s$
gives the zonoid trimmed region of Koshevoy and Mosler \cite{KM}.
We use the same Euclidean measure on parallel sections. The expected hull fraction is
\[
 C_K(N)=(d+1){N\choose d+1}
 \int_0^1 s^d(1-s)^{N-d-1}P_K(s)\,ds .
\]
Thus strict comparison for $0<s\le1/2$ suffices. Indeed replacing $f$ by $1-f$ gives $D_{1-s}=\mathbb E U-D_s$. The two sets have equal volumes in parallel hyperplanes, which recovers the comparison at $1-s$. See \cite[\S2]{Require} and \cite[Proposition~3.2]{PT}; the three-dimensional formula appears in \cite[Proposition~4.2]{Aiger}.

\smallskip
Here is a derivation of the integral that also fixes its normalization.
Choose Euclidean coordinates on the base and write \(g_i=(1,X_i)\).
Almost surely \(n=d+1\) sample points are affinely independent and
no \(n+1\) lie on a common sphere. For the first \(n\) points let
\(\Delta=|\det(g_1,\ldots,g_n)|\) and let \(p\) be the probability
content of their open circumball. We claim that for continuous \(w\),
\[
       \int_0^1 w(s)|D_s|\,ds=\frac1{n!}\E[\Delta w(p)].
\]
Indeed the empirical lift zonoid \(m^{-1}\sum_{i=1}^m[0,g_i]\)
converges almost surely to the lift zonoid of \(K\): its support
function is the empirical mean of \((a+v\cdot X_i)_+\), uniformly
on the unit sphere by boundedness and the strong law. Lift generator
\(g_i\) to \((g_i,|X_i|^2)\). For each \(n\)-subset a lower facet is found by
interpolating \(|X_i|^2\) there by an affine function. Each point
inside its circumball contributes the upper segment endpoint,
each point outside contributes zero, and the \(n\) interpolating
segments are free. General position gives all lower facets this way.
Their projections cover the zonotope by taking the lowest point of
each vertical fibre, and overlaps occur only on projected boundaries.
The first subset thus gives a tile of volume \(\Delta/m^n\) at
heights between \(J/m\) and \((J+n)/m\), where conditionally
\(J\sim\mathrm{Binomial}(m-n,p)\). The other tiles have the same
law. Since \(J/m\to p\) in mean square and
\(m^{-n}\binom mn\to1/n!\), uniform continuity of \(w\) gives the
claim by bounded convergence; the boundary of the limiting zonoid
has zero volume.

The lower faces of the convex hull of the paraboloid lifts of \(N\)
points likewise project to a triangulation. The simplex on the first
\(n\) points appears exactly when the other points avoid the circumball.
Its volume is \(\Delta/d!\). The same formula holds for \(N=n\)
with one simplex. Hence the expected volume is
\(\binom Nn\E[\Delta(1-p)^{N-n}]/d!\). Taking \(w(s)=(1-s)^{N-n}\)
and using \(|D_s|=s^d|K|P_K(s)\) gives the stated integral.

\subsection{Exponential tilting on the cone}
On the cone over $K$ put the probability density proportional to $\exp(-H(w))$ and write its random vector as $W=RU$. In affine coordinates on the section the full vector is $(R,RU_{\rm aff})$: the height coordinate participates in the tilt throughout. The radial variable $R$ has the gamma law of shape $n$ and rate one, independently of $U$. Write
\[
 F_K(y)=\sup_\theta\left\{\langle\theta,ny\rangle-
       \log\mathbb E\exp\langle\theta,W\rangle\right\},\qquad
 G_K(L)=\Pr\{F_K(U)\le L\}.
\]
For $s=e^{-L}$, the entropy bound $P_K(s)\le G_K(L)$ follows by giving the angular law density $f/s$ and keeping the original independent radius. Relative entropy is at most $L$, and the new mean is $n\mathbb E[Uf]/s$. Apply the entropy variational inequality. 

\subsection{The minimizing height}
Put $Z(\ell)=\int_C e^{-\ell(w)}\,dw$ for a strictly positive height.
The cone measure at height $\ell$ has mean $-\nabla\log Z(\ell)$.
For an interior point $y$ of the original base, the normalized closed
dual slice $\{\ell:\ell\ge0\text{ on }C,\ \ell(y)=1\}$ is compact:
a ball about $y$ in $C$ bounds the norm of every such functional.
At its boundary a functional vanishes on some unit ray of the closed
cone. Disjoint translates of a fixed interior ball along the ray give
infinite integral there. Fatou's lemma therefore gives an interior
minimizer of $Z(\ell)$, and its first variation makes the mean a
multiple of $y$. Differentiating $Z(t\ell)=t^{-n}Z(\ell)$ shows that
the multiple is $n$. Thus, for the cost of the full lifted vector,
\begin{equation}\label{eq:projective}
 T_K(y):=e^{-F_K(y)}=\frac{Z(\ell)}{Z(H)}
    =\min_{a(y)=1,\ a>0\ {\rm on}\ K}\E a(U)^{-n}.
\end{equation}
Indeed the tilt by $H-\ell$ has mean $ny$, and $(H-\ell)(ny)=0$.
The final equality follows by integrating out the positive height
along each ray through $K$. Here $a$ is the restriction of a linear
functional on the cone to the affine base.

\subsection{A reverse bound for the simplex}
For the simplex, we can make the reverse shift depend logarithmically on the smaller of $L$ and $n$. On the orthant the coordinates of $W$ are independent rate-one exponentials, and in barycentric coordinates
\[
 F_\Delta(y)=\sum_i(m_i-1-\log m_i)=-\sum_i\log m_i,\qquad m_i=ny_i .
\]
We claim that for an absolute $A\ge1$ and $h(L)=\log(A(1+\min\{L,n\}))$,
\[
 G_\Delta(L-h(L))\le P_\Delta(e^{-L}).
\]
Tilt the coordinates to independent exponentials of means $m_i$, so $W_i=m_i E_i$ under the new law. The log likelihood of this law relative to the original one is $F_\Delta(y)+D$, where $D=\sum_i(m_i-1)(E_i-1)$. If $F_\Delta(y)\le L$, then
\[
 \sigma^2=\operatorname{Var}D=\sum_i(m_i-1)^2\le C(L+L^2).
\]
Indeed, for $0<m\le2$ the scalar cost bounds $(m-1)^2/8$ from below, and for $m\ge2$ it bounds a constant times $m-1$ from below. Also $\sigma^2=\sum m_i^2-n\le n(n-1)$, which caps the loss for arbitrarily small retentions.

A halfspace through $y$ lifts to a centered linear inequality in the $E_i-1$. Project the isotropic vector $(E_i-1)_i$ onto the span of its normal and the coefficient vector of $D$. In dimension one or two a centered isotropic log-concave density is bounded below on a ball of absolute radius about zero, by Lov\'asz and Vempala \cite[Theorem~5.14(a),(d)]{LV}. The slab $|D|\le1$ cuts out volume at least $c/(1+\sigma)$ in this ball. The halfspace takes half by symmetry of the ball intersected with the slab. This also covers dependent normals and $D=0$. Undoing the tilt shows that each such halfspace has original probability at least $e^{-F_\Delta(y)}/[A(1+\min\{L,n\})]$. If $F_\Delta(y)\le L-h(L)$ this is at least $s$. In every direction the mean of the top $s$ fraction therefore lies beyond the projection of $y$, so $y\in B_s$ by support separation.

\section{An independent increment for homogeneous cones}\label{sec:homog}
\begin{theorem}[Homogeneous cone increment]\label{thm:homogeneous-increment}
Let $K$ be a base of a proper homogeneous cone $C$ of dimension $n=d+1$.
Let $U$ and $U_\Delta$ be uniform points in $K$ and $\Delta_d$,
respectively, and let $M$ be the dimension of the cone after its
isolated ray factors are removed, as in Theorem~\ref{thm:homintro}.
For the costs defined in Section~\ref{sec:retention},
\begin{equation}\label{eq:jump}
 F_K(U)\ \overset{\mathrm{law}}=\ F_{\Delta_d}(U_\Delta)+Z,\qquad
 \log\E e^{-tZ}\le-cM\min(t,1)\quad(t>0),
\end{equation}
where $Z\ge0$ is a compound Poisson variable independent of $U_\Delta$
and $c>0$ is absolute.
\end{theorem}

A compound Poisson variable with finite
intensity measure $\nu$ on $(0,\infty)$ is the sum of a Poisson
number of independent jumps, with mean count $\nu((0,\infty))$
and jump law $\nu/\nu((0,\infty))$. For zero intensity take $Z=0$.

\begin{proof}
We use the matrix realization in Graczyk, Ishi and Ko\l{}odziejek \cite[\S3.1]{GIK} for proper homogeneous cones (see also \cite{Ishi}). After a linear change of coordinates we can use $H(X)=\sum_i x_{ii}$, where diagonal blocks are $x_{ii}I_{m_i}$ and scalar diagonal coordinates are counted once. This is a strictly positive functional on the closed cone away from zero. Every other bounded height section is linearly equivalent. Indeed, homogeneity gives a cone automorphism taking the interior mean of the exponential law for the first height to that for the second. Its pushforward is another exponential law on the cone. The mean determines the height since the Hessian of \(\log Z\) is the positive definite covariance matrix. Thus the pushforward has exactly the second height. In this realization each strictly positive matrix admits a unique factorization $TT^\top$ with $T$ lower block triangular in the transitive group and $t_{ii}>0$. The block sizes \(m_i\) are fixed integers. The row-block condition \(BB^\top\in\R I_{m_i}\) for \(B\) in the \((i,j)\) space equips it with the norm satisfying \(BB^\top=\|B\|^2I_{m_i}\).

For the off-diagonal spaces $V_{ji}$, $j>i$, put
\[
 p_i=\sum_{j>i}\dim V_{ji},\quad q_i=\sum_{j<i}\dim V_{ij},
 \quad \alpha_i=1+p_i/2,\quad k_i=1+(p_i+q_i)/2 .
\]
Thus $\sum k_i=n$, and $M=\sum_{i:k_i>1}k_i$. Every nonisolated block has $k_i\ge3/2$. With the block norm $AA^\top=\|A\|^2I$ the decomposition $X=TT^\top$ gives
\[
 H(X)=\sum_i t_{ii}^2+\sum_{j>i}\|T_{ji}\|^2 .
\]
The Jacobian in column order is $2^r\prod_i t_{ii}^{1+p_i}$ for $r$ blocks. After earlier columns are subtracted, the new diagonal is $t_{ii}^2$ and the off-diagonal coordinates are $t_{ii}T_{ji}$. Hence for the reference cone law the diagonal squares are independent $\operatorname{Gamma}(\alpha_i,1)$ and the other block coordinates have independent centered Gaussian laws of variance $1/2$ in orthonormal block bases. Consequently the mean has diagonal $k_i I_{m_i}$ and zero off-diagonal blocks. This is the elementary triangular form of the Bartlett decomposition \cite{Bartlett}.

Congruence by a triangular matrix $A$ in this group has Jacobian $\prod_i a_{ii}^{2k_i}$. For diagonal matrices this follows by counting the coordinates. The unit triangular factor acts unipotently and has determinant one. If $Y=LL^\top$ is on the base, choose $A=\sqrt n L\,\operatorname{diag}(k_i^{-1/2}I_{m_i})$. The transported reference law is an exponential tilt of mean $nY$. The two heights $H$ and $H\circ (X\mapsto AXA^\top)^{-1}$ both take the value $n$ at this mean. The relative entropy of the tilted law is therefore minus the logarithm of the congruence Jacobian. The tilt attains the supremum defining $F_K$, since the tilted mean is the specified point. Its normalizing factor gives
\[
 e^{-F_K(Y)}=\prod_i(n l_{ii}^2/k_i)^{k_i}.
\]
In the real symmetric model $k_i=(r+1)/2$ for all $i$ and $n=r(r+1)/2$, so $e^{-F_K(Y)}=\det(rY)^{(r+1)/2}$. For complex density matrices of size $r$, $k_i=r$ and $n=r^2$. This gives $F_K(Y)=-r\log\det(rY)$, with the determinant taken on the $r\times r$ Hermitian matrix $rY$. Determinant moments themselves are classical, see Cappellini, Sommers and \.Zyczkowski \cite{CSZ}.

Write $g(t)=\log\E e^{-tF_K(U)}-\log\E e^{-tF_\Delta(U_\Delta)}$, where $U_\Delta$ is uniform in the simplex. The independent radius contributes the same factor $\Gamma(n+nt)/\Gamma(n)$ to both unnormalized integrals, so this logarithm is
\[
 g(t)=\sum_i\left[
 \log\frac{\Gamma(\alpha_i+t k_i)}{\Gamma(\alpha_i)}
 -t k_i\log k_i-k_i\log\Gamma(1+t)\right].
\]
The analysis of gamma ratios by this method is classical, see \cite{KP,BCK}.
In the trigamma integral, changing variables \(u=k_i v\) in the
term \(k_i^2\psi_1(\alpha_i+t k_i)\) gives the kernel
\(u e^{-tu}e^{-\alpha_i u/k_i}/(1-e^{-u/k_i})\), where
\(\psi_1=(\log\Gamma)''\). Subtracting the terms
\(k_i\psi_1(1+t)\) gives
\[
 \begin{split}
 g''(t)&=\int_0^\infty u e^{-(1+t)u}D(u)\,du,\\
 D(u)&=\frac{e^{u/2}}2\sum_i k_i\left[
 \frac{\exp\{u(q_i-p_i)/(4k_i)\}}{k_i\sinh(u/(2k_i))}
 -\frac1{\sinh(u/2)}\right].
 \end{split}
\]
Isolated terms vanish. If \(M=0\), the cone is an orthant and the excess random variable is identically zero. Assume \(M>0\) for the following estimate. Put $a_k=1/[k\sinh(u/(2k))]$. For
$k\ge3/2$ we have $a_k\ge a_{3/2}$. The nonisolated terms have
weights $k_i/M$, and the weighted average of the exponents
$u(q_i-p_i)/(4k_i)$ is zero. Jensen's inequality now gives
\[
 D(u)\ge\frac{M e^{u/2}}2
 \left[\frac{2}{3\sinh(u/3)}-\frac1{\sinh(u/2)}\right].
\]
The function $v/\sinh v$ strictly decreases on $(0,\infty)$, so the bracket is strictly positive. The same cancellation gives $D(u)=O(u)$ at zero, and $e^{-u}D(u)$ decays exponentially at infinity for each fixed cone, since all $\alpha_i/k_i>0$. Thus $\nu(du)=e^{-u}D(u)\,du/u$ is a finite positive measure. Stirling's formula for the digamma function gives $g'(\infty)=0$, and $g(0)=0$, so
\[
 g(t)=\int_0^\infty(e^{-tu}-1)\,\nu(du).
\]
This is the log Laplace transform of a compound Poisson sum with jump intensity $\nu$. Restricting to $1\le u\le2$ proves the asserted uniform gain. Taking this sum independent of $U_\Delta$ on a product space, uniqueness of the Laplace transform gives \eqref{eq:jump}.
\end{proof}

\subsection{The two-by-two Hermitian section} A complex two-by-two density matrix has the form
\[
 Y=\tfrac12\begin{pmatrix}1+z&x-iy\\ x+iy&1-z\end{pmatrix},
 \qquad x^2+y^2+z^2\le1.
\]
Its cost transform $e^{-F_K(Y)}$ is $(1-x^2-y^2-z^2)^2$. For a uniform point in the unit ball the mean is $3\int_0^1 r^2(1-r^2)^2\,dr=8/35$. For the tetrahedron the mean is $4^4\Gamma(4)/\Gamma(8)=32/105$. The ratio is $3/4$. Thus the strict inequality for this moment already occurs in dimension three. Passing to all sample sizes by the distributional argument will require a dimension hypothesis.

\section{From a distributional increment to all sample sizes}\label{sec:transfer}
\begin{proposition}\label{prop:mass-transfer}
Let \(U\) be uniform on a \(d\)-dimensional convex body \(K\) and
\(U_\Delta\) uniform on \(\Delta_d\). Suppose \(F_K(U)\)
stochastically dominates \(F_\Delta(U_\Delta)+Z\), where
\(Z\ge0\) is independent of \(U_\Delta\) and, for some \(\kappa>0\),
\[
                 \log\E e^{-tZ}\le-\kappa d\min\{t,1\}
                 \qquad(t>0).
\]
There is a \(d_0(\kappa)\) such that for \(d\ge d_0(\kappa)\),
\(P_K(s)<P_\Delta(s)\) for every \(0<s<1\), and
\(C_K(N)<C_{\Delta_d}(N)\) for every integer \(N\ge d+1\).
\end{proposition}

\subsection{Small retained fractions}
Let $G=G_\Delta$, extended by zero for nonpositive arguments. By convexity of $F_\Delta$, sublevel sets combine by Minkowski interpolation. Brunn--Minkowski implies that $G^{1/d}$ is concave on positive arguments. Thus $\log G$ is concave, and any supporting slope $b$ at $x>0$ satisfies $0<b\le d/x$. For the upper bound use scaling from the centroid. For positivity use $G(x)<1$ and $G(+\infty)=1$.

Set $x=L-h(L)>0$ and $g(t)=\log\E e^{-tZ}$.
Under the hypotheses of Proposition~\ref{prop:mass-transfer},
stochastic domination followed by the supporting-line inequality gives
\[
 \begin{aligned}
 P_K(e^{-L})&\le G_K(L)\le\mathbb E G(L-Z)\\
 &\le G(x)\exp\{b h(L)+g(b)\}<G(x)\le P_\Delta(e^{-L})
 \end{aligned}
\]
provided
\[
 \kappa d> h(L)\max\{1,d/(L-h(L))\}. \tag{S}
\]
For \(b\le1\) it suffices that \(h(L)<\kappa d\); for \(b>1\)
use \(b\le d/x\) and require \(h(L)/x<\kappa\).
First take \(L_0>\log2\) so large in terms of \(\kappa\) that
\(h(L)/(L-h(L))<\kappa/2\) for all \(L\ge L_0\), using
\(h(L)\le\log(A(1+L))\). Then take \(d\) sufficiently large
that \(\log(A(1+n))<\kappa d/2\). This covers all
\(0<s\le e^{-L_0}\), including arbitrarily small \(s\); the beta
integral samples progressively smaller fractions as \(N\) grows.

\subsection{Retained fractions in a compact interval}
Write $\mathcal L_K=(\det\operatorname{Cov}U)^{1/(2d)}|K|^{-1/d}$ with covariance and volume measured in the affine span. At its unique minimum $\mu=\mathbb EU$, $F_K$ has tangent Hessian
\[
 \nabla^2 F_K(\mu)=\frac n{n+1}(\operatorname{Cov}U)^{-1}.
\]
Indeed, center the section and write the lifted vector as $(R,R(U-\mu))$. The covariance is block diagonal with blocks $n$ and $n(n+1)\operatorname{Cov}U$. The Cram\'er Hessian is its inverse, and the argument is scaled by $n$. Applying Laplace's method in the fixed dimension and canceling the common
factor $(2\pi(n+1)/(nt))^{d/2}$ gives
\[
 \lim_{t\to\infty}\frac{\E\exp(-tF_K(U))}{\E\exp(-tF_\Delta(U_\Delta))}
       =(\mathcal L_K/\mathcal L_\Delta)^d .
\] The assumed stochastic order now gives
\[
 (\mathcal L_K/\mathcal L_\Delta)^d\le\lim_{t\to\infty}\exp g(t)\le e^{-\kappa d}.
\]
For this limit, outside any neighborhood of the mean there is a positive minimum cost by lower semicontinuity and compactness. Thus \(\mathcal L_K\le e^{-\kappa}\mathcal L_\Delta\).

Put both bodies separately in centered covariance-identity position. In these coordinates $P_K(s)^{1/d}=\mathcal L_K |D_s|^{1/d}/s$. Let $\Phi$ and $\phi$ denote the standard Gaussian distribution function and density. For $s\in[s_0,1/2]$ with fixed $s_0>0$, put $q=\Phi^{-1}(1-s)$. With $\kappa_d$ the unit ball volume we claim
\[
 (|D_s|/\kappa_d)^{1/d}\le\phi(q)+o(1)
\]
uniformly for any sequence of convex bodies, with a matching lower bound for the simplex. The fixed gap in \(\mathcal L_K\) then gives strict comparison
on \([e^{-L_0},1/2]\), since \(\phi(q)\) is bounded away from zero there.

For the upper bound, Urysohn's inequality \cite{Schneider} bounds the volume radius by the spherical mean of the support function. For every unit vector $u$,
\[
 h_{D_s}(u)\le sq+\mathbb E(\langle u,X\rangle-q)_+,
\]
where $X$ is the isotropic point. Klartag's central limit theorem \cite{Klartag} makes the
distribution functions of most projections uniformly close to the
standard Gaussian distribution function. If their distance is at
most \(\varepsilon\), the two hinge expectations differ by at most
\(T\varepsilon+2/T\) for \(0\le q\le T\): integrate the tail
probabilities on \([q,T]\) and use the unit second moments beyond
\(T\). On the exceptional directions the hinge expectation is bounded
by one. Averaging and using \(sq+\E(\xi-q)_+=\phi(q)\) for a
standard Gaussian \(\xi\) proves the uniform upper bound.

For the lower bound work in the hyperplane perpendicular to $\mathbf1$ in $\mathbb R^n$. With independent unit exponentials $E_i$, $S=\sum E_i$ and $P$ the orthogonal projection onto that hyperplane, write
\[
 X=\sqrt{n(n+1)}(E/S-\mathbf1/n),\qquad
 PE= SX/\sqrt{n(n+1)} .
\]
Then $X$ is isotropic on a simplex and independent of $S$. Take any sequence $s\to s_*\in[s_0,1/2]$ and unit directions $u$ with $\|u\|_\infty=o(1)$. Such directions have spherical measure tending to one, for example under the cutoff $\|u\|_\infty\le n^{-1/4}$ by the usual spherical coordinate tail bound. For fixed $\eta>0$ choose $a$ so the smooth mark $f=\Phi((u\cdot E-a)/\eta)$ has mean $s$. Conditioning this mark on $X$ preserves mass and first moment. If $f'$ denotes the derivative of the scalar function of $u\cdot E$, leave out coordinate $i$ and apply Taylor's theorem about $\sum_{j\ne i}u_j(E_j-1)$. The bounded second derivative and finite third moment give
\[
 \mathbb E[(E_i-1)f]=u_i\mathbb E f'+O_\eta(u_i^2).
\]
The Euclidean error tends to zero since $\sum u_i^4\le\|u\|_\infty^2$. Put \(c_n=\sqrt{n(n+1)}\). Since \(0\le f\le1\), Cauchy--Schwarz,
isotropy and independence of \(S\) and \(X\) give
\[
 \sup_{\|v\|=1,\,v\perp\mathbf1}
 \big|\E[(1-S/c_n)(v\cdot X)f]\big|
 \le\big(\E(1-S/c_n)^2\big)^{1/2}
 =\big(2-2\sqrt{n/(n+1)}\big)^{1/2}.
\]
This is an \(O(n^{-1/2})\) bound in Euclidean norm for
\(\E[(X-PE)f]\). The triangular-array central limit theorem yields
\[
 a\to\sqrt{1+\eta^2}\,\Phi^{-1}(1-s_*),\qquad
 \mathbb E f'\to \phi(\Phi^{-1}(1-s_*))/\sqrt{1+\eta^2}.
\]
Thus $D_s$ contains points within $o(1)$ of this multiple of $u$. To convert to a radial estimate, the body contains a ball of radius bounded below in terms of $s_0$. Indeed the admissible mark $s+s(\mathbf 1_{\{v\cdot X\ge0\}}-\Pr\{v\cdot X\ge0\})$ gives support at least $s\mathbb E|v\cdot X|/2$ for every unit $v$. The latter first absolute moment is bounded below by an absolute constant by the one-dimensional isotropic log-concave bound. Convexity now absorbs the $o(1)$ displacement at $o(1)$ radial cost. Integrating the radial function to the $d$th power over these directions, taking the $d$th root and then letting $\eta$ decrease to zero proves the lower bound. The sequential argument gives uniformity on the compact interval.

Complementation of marks gives the comparison for \(1/2<s<1\),
and the beta integral gives it for all \(N\ge d+1\). This proves
Proposition~\ref{prop:mass-transfer}. Theorem~\ref{thm:homintro}
follows from Theorem~\ref{thm:homogeneous-increment} with
\(\kappa=c\delta\).

\section{Products and affine joins}\label{sec:products}
Let \(B\) be a compact full-dimensional convex body, \(U_B\) uniform, \(p=1+\dim B\), and \(y\) interior. Write
\[
 T_B(y)=\min_{\ell(y)=1,\ \ell|_B>0}\mathbb E\ell(U_B)^{-p},
 \qquad F_B(y)=-\log T_B(y).
\]
Indeed integrating \(r^{p-1}e^{-r\ell(u)}\) over \(r>0\) yields \(\Gamma(p)\ell(u)^{-p}\). Optimizing the radial scale in the exponential-family dual forces \(\ell(y)=1\). The normalized closed dual slice is compact because \(y\) is interior. The integral diverges at the boundary by taking convex combinations of a minimizing vertex with all of \(B\) on scale \(t\), of mass \(t^{p-1}\), where the denominator is \(O(t)^p\). A minimizing boundary point can be used in place of a vertex.

\begin{theorem}\label{thm:product}
For any finite list of bodies \(B_i\) of positive dimensions \(d_i=p_i-1\), \(B=\prod_{i=1}^r B_i\), \(n=1+\sum_i d_i\), and interior \(y=(y_i)_i\),
\begin{equation}
 T_B(y)\le\prod_i T_{B_i}(y_i),\qquad F_B(y)\ge\sum_i F_{B_i}(y_i). \label{prod:1}
\end{equation}
If \(r\ge2\), equality holds only at the centroid.
\end{theorem}

\begin{proof} For affine \(h_i\) with \(h_i(y_i)=0\) put
\(\phi_i(t)=\log\mathbb E e^{t h_i(U_{B_i})}\) and \(M_i=\max h_i\ge0\), \(t>0\).
Then \(\phi_i\) is convex, strictly so unless \(h_i=0\). On the other hand \(t^{d_i}e^{\phi_i(t)}\) is log-concave. Indeed up to the fixed volume normalization it is the integral of \(e^{t h_i(z/t)}\mathbf1_{z\in tB_i}\) over \(z\), which is log-concave by Pr\'ekopa's theorem \cite{Prekopa}, since the exponent is affine in \((z,t)\) and the support is convex.

For an angular log mgf \(\phi\) of this type in dimension \(p-1\), with maximum angular value \(M\), define
\[
 I_p(s\phi)=\frac{p^p e^{-p}}{\Gamma(p)}
   \min_{\lambda>sM}\int_0^\infty
       t^{p-1}\exp\{s\phi(t)-\lambda(t-1)\}\,dt,\qquad 0\le s\le1 .
\]
For the uniform point in the product \(B\), the coordinates \(U_{B_i}\) are independent. Thus \(h=\sum_i h_i\) has angular log moment generating function \(\phi=\sum_i\phi_i\), to which the same definition applies in dimension \(n-1\). The minimum is attained at exactly one \(\lambda\). Indeed the integral diverges at the lower end because \(\phi(t)\ge tM-(p-1)\log t-O(1)\) for \(t\ge1\), by contracting the body about a maximizer in ratio \(1/t\). At infinity in \(\lambda\), integrate on \(1/4<t<1/2\). The log integral is strictly convex in \(\lambda\), with second derivative the variance of \(t\) under the corresponding law. The normalized density at the minimum has mean one by differentiation. Local uniform differentiation in \(s,\lambda\) follows by exponential domination, using \(|\phi(t)|=O(t)\). The implicit function theorem applies, including one-sided derivatives at the endpoints. Thus
\[
 I_p(0)=1,\qquad
 \frac{d}{ds}\log I_p(s\phi)=\mathbb E_{\mu_{p,s,\phi}}\phi(t),
\]
where \(\mu_{p,s,\phi}\) is that minimizing law.

Write \(\mu\) for the common law with \(n,\sum_i\phi_i\), and \(\mu_i\) for the law with \(p_i,\phi_i\), at the same \(s\). Their density ratio is, up to a constant,
\[
 \frac{d\mu}{d\mu_i}(t)\ \propto\
 e^{-(\lambda-\lambda_i)t}
 \prod_{j\ne i} (t^{d_j})^{1-s}(t^{d_j}e^{\phi_j(t)})^s.
\]
It is log-concave. Consequently \(\mu\) is below \(\mu_i\) in convex order. To see this, two unequal positive densities with equal mass and mean and this ratio must have an interval of positive difference, with negative difference on both sides. A single crossing contradicts equality of the means. Subtract from a convex test function the affine interpolant at the two endpoints of that interval and integrate. This also proves strictness for strictly convex tests when the two laws differ. Here for \(r\ge2\) the ratio tends to zero at \(t=0\), so the laws do differ.

Apply this order to each \(\phi_i\), add and integrate the derivative formula from zero to one. This gives \(I_n(\sum_i\phi_i)\le\prod_i I_{p_i}(\phi_i)\), strictly if at least one \(h_i\) is nonzero and \(r\ge2\). Finally, at \(s=1\) the expression being minimized is
\[
 e^{\lambda-p}(p/\lambda)^p
 \mathbb E(1-h(U_B)/\lambda)^{-p}.
\]
The first factor is at least one and the second is at least \(T_B(y)\). Taking \(h=p(1-\ell_*)\) for a minimizing functional and \(\lambda=p\) realizes equality. Every sum \(\sum_i h_i\) gives an admissible angular test on the product. Choosing each \(h_i\) optimal proves \eqref{prod:1}. The zero test is optimal just when the marked point is the centroid, by Jensen and the first variation at the constant functional. This proves the equality assertion. \end{proof}
\subsection{Merging simplex factors}
Write \(\mathcal S_p\) for \(F_{\Delta_{p-1}}(U)\), with \(\mathcal S_1=0\). For barycentric coordinates \(x_i\), \(T_{\Delta_{p-1}}(x)=\prod_i p x_i\), by minimizing \(\prod\ell_i^{-1}\) under \(\sum x_i\ell_i=1\). Thus
\[
 \mathbb E e^{-a \mathcal S_p}
 =p^{pa}\frac{\Gamma(p)\Gamma(1+a)^p}{\Gamma(p+pa)}
 =\prod_{j=1}^{p-1}\frac{\Gamma(1+a)\Gamma(1+j/p)}
                           {\Gamma(1+a+j/p)},\qquad a>-1 .
\]
The last identity is Gauss multiplication. It is also the transform of minus the log of a product of independent \(\mathrm{Beta}(1,j/p)\) variables. 

For independent \(\mathcal S_p,\mathcal S_q\) and \(n=p+q-1\),
\[
 \mathcal S_p+\mathcal S_q\ \overset{\rm law}=\ \mathcal S_n+Z_{p,q}
\]
with the summands on the right independent and \(Z_{p,q}\) compound Poisson, with measure
\[
 \nu_{p,q}(du)=
 \frac{e^{-u}[S_n(u)-S_p(u)-S_q(u)]}{u(1-e^{-u})}\,du,\qquad
 S_p(u)=\sum_{j=1}^{p-1}e^{-uj/p}
       =\frac{1-e^{-u}}{e^{u/p}-1}-e^{-u}.
\]
For a single beta factor, integrate the digamma difference from zero
to $a$. Its log transform is the integral of $e^{-au}-1$ against
\[
  \frac{e^{-u}(1-e^{-uj/p})}{u(1-e^{-u})}\,du.
\] Subtraction gives the stated measure. For each \(u>0\) the last expression for \(S_p\) is strictly convex as a function of real \(p>0\). The sign of its second derivative is the sign of \(z\coth(z/2)-2>0\), \(z=u/p\). Since \(S_1=0\), the bracket is nonnegative, and for \(p,q\ge2\) it is at least \(S_3-2S_2>0\). The constant and linear terms at \(u=0\) cancel, so the measure is finite there. Exponential decay controls infinity and gives finite exponential moments of orders less than one. Restricting to \(1\le u\le2\) gives an absolute \(c>0\) with
\begin{equation}
 \log\mathbb E e^{-aZ_{p,q}}\le -c\min(a,1)
 \qquad(p,q\ge2,\ a>0).                                    \label{prod:2}
\end{equation}
\subsection{Iterated products and joins}
Start with any leaves for which \(F_B(U_B)\) stochastically dominates an independent sum \(\mathcal S_p+Z_B\), where \(Z_B\ge0\) and \(\log\mathbb E e^{-aZ_B}\le-c m_B\min(a,1)\). A simplex or point qualifies with \(m_B=0\). By Section~\ref{sec:homog}, bases of proper homogeneous cones qualify with \(m_B\) the nonisolated block dimension. The same dimension-independent \(c\) must work over the leaves, and can be decreased to meet \eqref{prod:2}.

Form any finite expression from the leaves by Cartesian products and affine joins, allowing affine equivalences at each step. For a join, take the convex hull of the factors in affinely independent positions, so that its dimension is \(\sum_i(1+\dim B_i)-1\). A join with a point is a pyramid. At each Cartesian product discard the point factors and let \(r\) be the number of remaining factors. An empty product is a point. Then, for the resulting body \(K\) of dimension \(d\),
\begin{equation}
 F_K(U_K)\ \ge_{\rm st}\ \mathcal S_{d+1}+Z,\qquad
 \log\mathbb E e^{-a Z}\le -c M\min(a,1),\quad a>0,
 \label{prod:3}
\end{equation}
where \(Z\ge0\) is independent of \(\mathcal S_{d+1}\). The parameter \(M\) is the sum of the leaf parameters \(m_B\) plus \(r-1\) for each Cartesian product with \(r\ge2\) remaining factors. A product with at most one remaining factor and every join contribute zero to this last sum.

We prove \eqref{prod:3} by induction in distribution. At a product, apply \eqref{prod:1} to independent uniform points in its factors and merge their simplex variables successively. At a join of \(r\) factors of dimensions \(p_i-1\), put \(n=\sum_i p_i\). A uniform point in the join has independent uniform factor points \(U_i\) and a vector of weights \(W\sim\mathrm{Dirichlet}(p_1,\ldots,p_r)\) independent of all the \(U_i\). Indeed, on the product of the cones the heights are independent \(\mathrm{Gamma}(p_i,1)\) variables independent of the factor points. Dividing the heights by their sum gives \(W\). On this product of cones the radial rescaling of block \(i\) changes its cost by
\(p_i[nW_i/p_i-1-\log(nW_i/p_i)]\). Thus the cost of the join is
\[
 \sum_i F_i(U_i)-\sum_i p_i\log(nW_i/p_i).
\]
Adding this radial term to independent \(\mathcal S_{p_i}\)'s gives exactly the law of \(\mathcal S_n\) because the join of simplices is a simplex. Take the couplings for distinct factors independently and choose \(W\) independently of all these couplings. The sum of the factor increments is then independent of the new simplex variable, which completes the induction.

Consequences valid in every total dimension include the moment tests
\(\mathbb E T_K^a\le\mathbb E T_\Delta^a\) for \(a>0\) and the reverse inequality for \(-1<a<0\), both strict if \(M>0\), with infinity permitted on the latter left side. The positive moment ratio is at most \(\exp(-c M\min(a,1))\). These statements apply directly to any iterated product and join of simplices, without the homogeneous cone calculation. The coupling statement is weaker than complete monotonicity of the actual ratio.

For \(M\ge\delta d\) and \(d\) sufficiently large in terms
of \(\delta>0\), Proposition~\ref{prop:mass-transfer} gives strict
comparison at every retained fraction and every \(N\ge d+1\). The cube
\([0,1]^d\) illustrates the gain coming from products alone: its
\(d\) interval factors have zero individual parameter, while their
product contributes \(M=d-1\). Thus for every sufficiently large
\(d\) the cube has strictly smaller expected hull fraction than
the simplex for every \(N\ge d+1\).

\section{Sections with geometric-mean ball fibers}\label{sec:balls}
Fix $p\ge1$ and $m\ge1$. Let $r_j\ge2$ be integers and $q_{ji}\ge0$ satisfy $\sum_{i=1}^p q_{ji}=1$ for $1\le j\le m$. Put $R=\sum_j r_j$, $n=p+R$, $d=n-1$, and
\[
 G_j(x)=\prod_{i=1}^p x_i^{q_{ji}},\qquad
 C=\{(x,z):x_i>0,\ \|z_j\|_2<G_j(x),\ z_j\in\mathbb R^{r_j}\}.
\]
Let $K$ be the closure of the section $H(x,z)=\sum_i x_i=1$. Weighted geometric means are concave, so this is a full-dimensional compact convex body in that section. Powers zero mean omitted factors. Each column of zero weights contributes an ordinary one-dimensional cone factor.

\begin{theorem}\label{thm:ball}
For any fixed $\delta>0$, whenever $R\ge\delta d$ and $d$ is sufficiently large depending on $\delta$, the strict comparison
\[
 \frac{|D_s(K)|}{|K|}<\frac{|D_s(\Delta_d)|}{|\Delta_d|}
\]
holds for all $0<s<1$, hence $C_K(N)<C_{\Delta_d}(N)$ for every integer $N\ge d+1$.
\end{theorem}

The case $p=1$ gives every Cartesian product of Euclidean balls of dimensions at least two. A positive weighted height in the $x$ variables gives an affinely equivalent section by diagonal scaling. No assertion is made about heights involving $z$. In general these cones need not be homogeneous. For $p=3$, one fiber and $q_i=1/3$, any boundary point with all $x_i>0$ lies on an extreme ray. Equality in the triangle inequality and in the superadditive weighted geometric mean for a decomposition into two nonzero cone vectors forces proportionality, including exclusion of nonzero summands with a vanishing coordinate. Hence a proper face of dimension at least two must lie in $\{z=0,\ x_i=0\}$ for some $i$ (take a relative interior point). The extreme rays contained in such faces are precisely the three positive coordinate rays. Their span is a proper linear subspace meeting the interior. Every automorphism preserves that span, precluding transitivity.

\subsection{A scalar bound for the cost}

Use the probability density proportional to $e^{-H}$ on the cone. Write $W=(X,Z)$, define $T(y)=e^{-F_K(y)}$ for the cone rate at $ny$, and put
\[
 k_i=1+\theta_i,\qquad \theta_i=\sum_j r_j q_{ji}.
\]
Then $\sum_i k_i=n$. Integrating out all ball fibers gives independent $X_i\sim\Gamma(k_i,1)$ and $Z_j=G_j(X)V_j$, with $V_j$ mutually independent uniform unit-ball points independent of $X$. The section point has coordinates $(x_i,z_j)=(X_i/H(W),G_j(x)V_j)$.

For a deterministic interior section point $y=(x,G_j(x)v_j)$ set $u_j=\|v_j\|$. Diagonal multiplication by $a_i=n x_i/k_i$ on the $X$ coordinates and by $G_j(a)$ on each $Z_j$ is a cone automorphism carrying $w_0=(k_i,G_j(k)v_j)$ to $ny$. Both have height $n$. The determinant is $\prod_i a_i^{k_i}$. Minimizing the tilt normalizer under $\ell(ny)=n$, and changing variables by this automorphism, gives
\[
 T(y)=\prod_i (n x_i/k_i)^{k_i}\ t(v),\qquad
 t(v)=\inf_{\ell(w_0)=n}\mathbb E e^{H(W)-\ell(W)}
\]
where admissible $\ell$ are strictly positive on the closed cone away from zero.

We show $t(v)\le\prod_j(1-u_j^2)^{c_j}$ for explicit $c_j>0$. Set $A_j=\sum_i q_{ji}X_i/k_i$ and $B_j=G_j(X)/G_j(k)\le A_j$. Choose a unit vector $e_j$ along $v_j$, arbitrary if it vanishes, and set
\[
 b_j=\begin{cases}
       3u_j/(1-u_j^2),& r_j=2,\\
       r_j u_j/(1-u_j^2),&r_j\ge3,
      \end{cases}
 \quad a_j'=b_j u_j,\qquad
 H(W)-\ell(W)=\sum_j[b_j Z_j\cdot e_j/G_j(k)-a_j' A_j].
\]
This functional satisfies the mean constraint. For $q_{ji}>0$ define
$\lambda_{ji}=r_j k_i/(k_i-1)>r_j$. Since $b_j-a_j'<r_j$ (for disks it is $3u_j/(1+u_j)<3/2$), positivity follows by bounding the score above by $\sum_j(b_j-a_j')A_j$. The coefficient on each $X_i$ in that sum is strictly less than one because $\sum_j r_j q_{ji}=k_i-1$.

Given $X$, replace each $B_j$ in the exponential moment by $A_j$ using evenness and convexity of the moment generating function of $V_j\cdot e_j$. With $D_j=V_j\cdot e_j$ and $s_j=b_jD_j-a_j'$, integrate out $X$. For every column with $\theta_i>0$ the weights $r_j q_{ji}/\theta_i$ sum to one. Jensen's inequality for $-\log(1-t)$ gives
\[
 \prod_i(1-\textstyle\sum_j q_{ji}s_j/k_i)^{-k_i}
 \le\prod_{j,i:q_{ji}>0}(1-s_j/\lambda_{ji})^{-q_{ji}\lambda_{ji}}.
\]
Columns with $\theta_i=0$ contribute one on the left. Independence across $j$ and H\"older's inequality within each row yield
\begin{equation}
 t(v)\le\prod_{j,i:q_{ji}>0}
 \left[\mathbb E(1-(b_jD_j-a_j')/\lambda_{ji})^{-\lambda_{ji}}\right]^{q_{ji}}. \label{ball:moment}
\end{equation}
For fixed $s<\lambda$, $(1-s/\lambda)^{-\lambda}$ is decreasing in $\lambda>0$ by convexity of $-\log(1-t)$ and its zero at $t=0$. For each row $r=r_j$ we may therefore use $\lambda=r+1$ whenever $k_i\le r+1$, and $\lambda=r$ otherwise. The formula $\lambda_{ji}=r k_i/(k_i-1)$ ensures these replacements decrease the rate.

\subsection{The scalar ball estimates}

Write $u=u_j$, $z=u^2$, $D=D_j$ and $a'=bu$. The coordinate $D$ in an $r$-dimensional unit ball satisfies
\[
 \mathbb E(1-vD)^{-\lambda}
 =\sum_{\ell\ge0}
 \frac{(\lambda/2)_\ell((\lambda+1)/2)_\ell}{((r+2)/2)_\ell\ell!}\,v^{2\ell},\qquad |v|<1.
\]
This follows by the binomial series, symmetry and $D^2\sim{\rm Beta}(1/2,(r+1)/2)$. In \eqref{ball:moment} use $v=b/(\lambda+a')<1$ and multiply by $(1+a'/\lambda)^{-\lambda}$. The following table gives exponents $c_{ji}$ such that the expectation in \eqref{ball:moment} is at most $(1-z)^{c_{ji}}$.

\[
\begin{array}{c|cc}
 & k_i\le r+1 & k_i>r+1\\
r & \lambda=r+1 & \lambda=r\\ \hline
2 & 3/2 & 21/16\\
r\ge3 & r(r+2)/(2(r+1)) & r(r+3)/(2(r+2))
\end{array}
\]

For $\lambda=r+1$ the series equals $(1-v^2)^{-(r+1)/2}$. At $r=2$ this gives the first entry exactly. At $r\ge3$ the resulting expectation is
\[
 \left[\frac{1-z}{1-z/(r+1)^2}\right]^{(r+1)/2}.
\]
Use $\log(1-z/(r+1)^2)\ge\log(1-z)/(r+1)^2$.

For $\lambda=r\ge3$, $v=u$. With $a=r/2$, $b_0=(r+1)/2$, $c=(r+2)/2$, one has $(a+\ell)(b_0+\ell)/(c+\ell)\le ab_0/c+\ell$ since $(c-a)(c-b_0)\ge0$. Thus the series is bounded above by $(1-z)^{-ab_0/c}$. The front factor $(1-z)^r$ gives the stated exponent.

For $\lambda=r=2$ the series is $2/(s(1+s))$, $s=\sqrt{1-v^2}$, as follows by expanding $2[(1-v^2)^{-1/2}-1]/v^2$. Now $v=3u/(2+z)$. Setting $w=\sqrt{(1-z)/(4-z)}$ gives the whole expectation
\[
 T_2(z)=\frac{8w^3}{(1-w)(1+2w)},\qquad
 1-z=\frac{3w^2}{1-w^2}.
\]
The derivative of $\log T_2$ with respect to $\log(1-z)$ is $(3+5w-2w^3)/(2+4w)$, decreasing for $0\le w\le1/2$ and equal to $21/16$ at $1/2$. Since $T_2(0)=1$, integration toward negative $\log(1-z)$ gives the claimed upper bound.

Define $c_j=\sum_i q_{ji}c_{ji}$, omitting zero weights. Then
\[
 T(y)\le T_*(y):=\prod_i(n x_i/k_i)^{k_i}\prod_j (1-u_j^2)^{c_j}.
\]
The first product is at most one by weighted AM--GM, so $F_*=-\log T_*$ is nonnegative.

\subsection{The Laplace transform of the bounding cost}

Let $g(t)=\log\mathbb E T_*^t-\log\mathbb E T_{\Delta_d}^t$, with expectations at uniform section points. The normalized coordinates $x$ have Dirichlet parameters $k_i$, independently of $u_j^2\sim{\rm Beta}(r_j/2,1)$. Cancellation of the common gamma radius gives
\[
 \begin{aligned}
 g(t)={}&\sum_i[\log\Gamma(k_i(1+t))-\log\Gamma(k_i)-k_i t\log k_i-k_i\log\Gamma(1+t)]\\
 &+\sum_j[\log\Gamma(1+c_j t)+\log\Gamma(1+r_j/2)-\log\Gamma(1+r_j/2+c_j t)].
 \end{aligned}
\]
The trigamma integral yields
\[
 g''(t)=\int_0^\infty u e^{-(1+t)u}D(u)\,du,\qquad
 D(u)=\sum_j L_j(u)-\sum_i S_{k_i}(u),
\]
where
\[
\begin{aligned}
 S_k(u)&=\frac{k}{1-e^{-u}}-\frac1{1-e^{-u/k}},&
 \beta_j&=1-\frac{r_j+2}{4c_j},\\
 L_j(u)&=\frac{e^{u-u/c_j}(1-e^{-r_j u/(2c_j)})}{1-e^{-u/c_j}}
       =e^{\beta_j u}\frac{\sinh(r_j u/(4c_j))}{\sinh(u/(2c_j))}.
\end{aligned}
\]
We need the finite-column estimate
\begin{equation}
 0\le S_k(u)\le(k-1)\left(\frac12+\frac{k+1}{12k}u\right),\qquad k\ge1,\ u>0. \label{ball:column}
\end{equation}
For example, the standard partial fraction expansion $\frac1{1-e^{-u}}=\frac1u+\frac12+2u\sum_{\ell\ge1}(u^2+4\pi^2\ell^2)^{-1}$ gives
\[
 S_k(u)-\frac{k-1}{2}=2u\sum_{\ell\ge1}
 \frac{k(k^2-1)a_\ell^2}{(u^2+a_\ell^2)(u^2+k^2 a_\ell^2)},
 \qquad a_\ell=2\pi\ell.
\]
Drop $u^2$ in both denominators and use $2\sum a_\ell^{-2}=1/12$. This proves \eqref{ball:column}.

For every positive entry $q_{ji}$ the table satisfies
\[
 1-\frac{r_j+2}{4c_{ji}}\ge\frac{k_i+1}{6k_i}.
\]
In dimension two the left sides are $1/3$ and $5/21$ respectively, with the latter compared to at most $2/9$. For $r\ge3$ the left sides are $(r-1)/(2r)\ge1/3$ and $1-(r+2)^2/(2r(r+3))\ge11/36$, with the latter compared to at most $5/24$. Concavity in the positive exponent gives
\[
 \beta_j\ge\sum_i q_{ji}\frac{k_i+1}{6k_i}\ge\frac16.
\]
Since $r_j\ge2$, monotonicity of $\sinh(x)/x$ gives $L_j(u)\ge(r_j/2)e^{\beta_j u}$. As $\theta_i=k_i-1=\sum_j r_j q_{ji}$, \eqref{ball:column} now gives the uniform estimate
\[
 D(u)\ge\sum_j\frac{r_j}2(e^{\beta_j u}-1-\beta_j u)
       \ge\frac{R}{2}(e^{u/6}-1-u/6)>0.
\]
The constant terms cancel at zero, so $D(u)=O(u)$ there. For each fixed finite set of parameters, $e^{-u}D(u)$ decays exponentially at infinity. With $g(0)=0$ and $g'(\infty)=0$ by the digamma asymptotics, the finite measure $\nu(du)=e^{-u}D(u)\,du/u$ therefore satisfies
\[
 g(t)=\int_0^\infty(e^{-tu}-1)\nu(du)\le-c R\min(t,1),\qquad t>0,
\]
for an absolute $c>0$ obtained from $1\le u\le2$. Hence $F_*$ has the law of $F_\Delta$ plus an independent nonnegative compound Poisson variable. The actual cost $F_K\ge F_*$ on the same uniform sample. Equality of the actual law with a convolution is unnecessary.

In particular, $F_K(U)$ stochastically dominates $F_\Delta(U_\Delta)+Z$ with
$\log\E e^{-tZ}\le-cR\min(t,1)$ for $t>0$. Proposition~\ref{prop:mass-transfer}
now gives Theorem~\ref{thm:ball}. These sections may also serve as
leaves in the iterated products and joins of Section~\ref{sec:products},
with leaf parameter \(R\); the bound on the increment holds in every
dimension. The Poisson identity concerns the bounding cost \(F_*\);
the comparison with the actual cost is one-sided.

\section{A necessary moment inequality}\label{sec:necessity}
For a \(d\)-dimensional body \(B\) put \(T_B=e^{-F_B}\) and
\(n=d+1\). Suppose that for an unbounded sequence of positive
integers \(m\), the \(m\)-fold affine join of \(B\) satisfies the
simplex comparison for every sample size \(N\ge mn\). The
generalized Sylvester conjecture would give this hypothesis for
every \(B\). Then every real \(a>0\) satisfies
\[
 \mathbb E T_B(U)^a\le
 n^{na}\frac{\Gamma(n)\Gamma(1+a)^n}{\Gamma(n+na)}. \tag{M}\label{eq:moment}
\]
The right side is the simplex moment. Letting \(a\to\infty\)
in the ratio of the two moments and using the Hessian calculation in
Section~\ref{sec:transfer} also gives
\(\mathcal L_B\le\mathcal L_{\Delta_d}\). The compound Poisson identity
proves \eqref{eq:moment} for every homogeneous cone, without any
restriction on dimension or \(M\).

To see necessity, let $R_B(y)=\sup\{s:y\in B_s\}$. The sets $B_s$ are nested since a mark can be scaled down. Thus $\Pr(R_B(U)\ge s)=P_B(s)$ up to immaterial endpoints. The angular entropy argument gives $R_B\le T_B$. The reverse estimate $R_B\ge T_B/(An)$ uses the same slab proof as in Section~\ref{sec:retention} for the mean-matched exponential tilt of the reference cone law. We give the changes required for a general base.

Let $\ell$ be the minimizing height in \eqref{eq:projective}.
The centered likelihood fluctuation is $(H-\ell)(W-ny)$. Its standard deviation is at most $n+\sqrt n$, since $\ell(W)$ is gamma of shape $n$, and $H(W)$ is a nonnegative log-concave variable of mean $n$. Its survival function $p$ has $p(x+y)\le p(x)p(y)$ for $x,y\ge0$ by concavity of $\log p$. Integrating this inequality twice gives second moment at most twice the squared mean. Whiten the tilted law and apply the same one- or two-dimensional slab argument.

For $0<a<n$, expand $s^{a-n}=(1-(1-s))^{-(n-a)}$ in nonnegative powers of $1-s$. The all-$N$ comparisons, the beta integral and monotone convergence then compare $\int_0^1 s^{a-1}P_B(s)\,ds$, hence $\mathbb E R_B^a$, with the simplex. Apply this to the $m$-fold affine join, that is, the base of the product of $m$ copies of the cone, with total height one. The join has dimension $mn-1$, so any fixed $a>0$ is eligible for large $m$. Its uniform point has independent block directions $U_i$ and block weights $W\sim\operatorname{Dirichlet}(n,\ldots,n)$, with independence between the vector of weights and the directions. Additivity of the product rate and radial homogeneity give
\[
 T_{\rm join}=\prod_{i=1}^m (mW_i)^n\prod_{i=1}^m T_B(U_i).
\]
Indeed, rescaling a mean $nU_i$ to $cnU_i$ adds $n(c-1-\log c)$ to the cost. The linear terms cancel upon summing. The simplex has the same weight law. Cancel that common moment, take \(m\)th roots along the assumed
sequence, and use \((Amn)^{a/m}\to1\). This proves \eqref{eq:moment}.

For $-1<a<0$ the necessary inequality reverses, allowing infinite left side. Integrate $1-P_B(s)$ against $(-a)s^{a-1}$ to obtain $\mathbb E R_B^a-1$. Expand the same kernel and subtract each normalized comparison from the common integral of the weight before summing. This gives the reverse moment order for $R$. Now use $T^a\le R^a\le(Amn)^{-a}T^a$ on the join. The shared Dirichlet moment is finite for $a>-1$, so the cancellation still works. If either moment test fails, then for every sufficiently large
\(m\) there is a sample size \(N\ge mn\) at which the comparison
fails for the \(m\)-fold join. The expansion in powers of \(1-s\)
uses the comparisons at all sample sizes on each join.

\section{Removing a leaf from a positive semidefinite matrix}
\label{sec:forest}

We turn to Theorem~\ref{thm:forestintro}.  The first step is to
identify the part of the section that corresponds to a single leaf.
Up to affine equivalence, the real case gives a disk attached to
the smaller section at a point of the bounding circle.  The complex
case gives a solid three-dimensional ball marked on its sphere.  The point
of attachment matters.  In particular, centering the ball at that
point would change the convex hull.

\subsection{The section on one edge}

Let \(G=(V,E)\) be a finite simple graph with at least one vertex.
Work over \(\mathbb F=\R\) or \(\mathbb C\), and put
\(\beta=\dim_{\R}\mathbb F\).  In the real vector space of self-adjoint
matrices on \(\mathbb F^V\) consider the closed cone
\[
 \mathcal C_G=\{X=X^*\succeq0:\ X_{ij}=0
        \text{ if }i\ne j\text{ and }\{i,j\}\notin E\}.
\]
All these zeros are prescribed entries of \(X\) itself.  Allowing them
to vary in a positive semidefinite completion would give a different
problem.  For a real linear functional \(H\) strictly positive on
\(\mathcal C_G\setminus\{0\}\), write
\[
 K_G=\{X\in\mathcal C_G:H(X)=1\},\qquad
 d=\dim K_G=|V|+\beta |E|-1.
\]
Indeed, the identity matrix is interior relative to the space with
the prescribed zeros, and \(H\) is bounded away from zero on the
unit sphere in the cone.  For subgraphs we embed matrices by filling
the other entries with zeros and use the restriction of the same
height.

On one edge the cone consists of the positive semidefinite matrices
of size two.  The restricted height has the form
\(H(X)=\operatorname{tr}(BX)\) with \(B=B^*\).  Evaluating on \(xx^*\)
shows that \(B\) is positive definite.  Thus the congruence
\(X\mapsto B^{1/2}XB^{1/2}\) takes the section to trace one.  The
parametrization
\begin{equation}\label{forest:ball}
  \frac12\begin{pmatrix}1+t&z\\\overline z&1-t\end{pmatrix},
  \qquad t\in\R,\quad z\in\mathbb F,\quad t^2+|z|^2\le 1
\end{equation}
identifies it with the ball of dimension \(m=1+\beta\).
The rank-one matrices form its boundary.  Consequently the section
at the original height is an ellipsoid, and any of its rank-one
points maps to the sphere.

\begin{lemma}\label{forest:leaf}
Suppose \(u\) is a leaf of \(G\) with neighbour \(v\).  Let \(G'\)
be the graph obtained by deleting \(u\) and write \(K_{uv}\) for
the section on the edge \(\{u,v\}\).  Then
\[
 K_G=\conv(K_{G'}\cup K_{uv}),\qquad
 \aff K_{G'}\cap\aff K_{uv}=\{a\},\qquad
 a=\frac{E_{vv}}{H(E_{vv})},
\]
where \(E_{vv}\) is the matrix with a single \(1\) at \((v,v)\).
The point \(a\) belongs to both sections.  Their direction spaces are
complementary in the direction space of \(\aff K_G\).
\end{lemma}

\begin{proof}
The splitting of a sparse positive semidefinite matrix over the
cliques of a chordal graph is classical \cite{Agler}.  For a leaf
the calculation works for any remaining graph.  In the order
\(u,v,V\setminus\{u,v\}\), write
\[
 X=\begin{pmatrix}
       s&b&0\\
       \overline b&t&y^*\\
       0&y&A
    \end{pmatrix}\succeq0 .
\]
If \(s>0\), subtract the matrix supported on \(u,v\) with block
\[
    \begin{pmatrix}s&b\\ \overline b&|b|^2/s\end{pmatrix}.
\]
This block is positive semidefinite of rank one.  The remaining
matrix has zero row and column at \(u\), and its restriction to
\(G'\) is the positive semidefinite Schur complement of \(s\).
Only the entry at \(v,v\) has changed on \(G'\), so all prescribed
zeros are preserved.  If \(s=0\), positivity forces \(b=0\), and we
can take the edge summand to be zero.

This proves that the cone on \(G\) is the sum of the two smaller
cones, since the reverse inclusion follows by addition.  At height
one the heights of the summands are nonnegative and add to one.
Dividing each nonzero summand by its own height therefore gives the
convex hull assertion.  The two matrix spaces intersect in the line
through \(E_{vv}\).  Its section consists of \(a\), which lies in
both sets.  The two direction spaces have trivial intersection and
their dimensions add to \(d\), as deletion removes one diagonal and
one off-diagonal parameter over \(\mathbb F\).
\end{proof}

\subsection{A marked attachment}

In coordinates along the complementary spaces of
Lemma~\ref{forest:leaf}, the convex hull has the following form.
Let \(P\subset\R^b\) be a convex body, \(a\in P\), and let
\(T\subset\R^m\) be a convex body containing \(0\).  A point is
allowed as the base when \(b=0\).  Set
\[
 A(P,a,T)=\conv\big((P\times\{0\})\cup(\{a\}\times T)\big).
\]
Here \(0\) marks the point of \(T\) attached to \(a\).  Translating
the common point and choosing bases in the two direction spaces
shows that \(K_G\) is affinely equivalent to this construction with
\(P=K_{G'}\) and \(T\) the edge ellipsoid translated to place its
mark at \(0\).

For each \(q\in P\) let
\begin{equation}\label{forest:W}
 W(q)=\max\{w\in[0,1]:q=(1-w)p+wa\text{ for some }p\in P\}.
\end{equation}
The pairs \((q,w)\) in this definition form the compact convex hull
of \(P\times\{0\}\) and \((a,1)\).  In particular \(W\) is concave
and upper semicontinuous.  Every weight between \(0\) and \(W(q)\)
is possible.  The section of the attachment above \(q\) is
\begin{equation}\label{forest:fibre}
 \{x:(q,x)\in A(P,a,T)\}=\bigcup_{0\le w\le W(q)}wT=W(q)T,
\end{equation}
where the last equality uses \(0\in T\).  Neither mark need be
interior.  On the interior of \(P\), \(W\) is continuous and
strictly positive.  In fact, for \(q\ne a\) the line from \(a\)
through an interior \(q\) can be extended in \(P\) beyond \(q\),
and \(W(a)=1\).

\subsection{The path on three vertices}

Consider the real path \(u,v,w\) at trace one.  In the notation
\[
 X=\begin{pmatrix}
   s&b&0\\ b&1-s-t&c\\ 0&c&t
 \end{pmatrix}
\]
the two edge disks have coordinates \((s,b)\) and \((t,c)\).
They meet at \(E_{vv}\), the origin in both coordinate systems.
For \(s,t>0\) the Schur complement of the diagonal block on
\(\{u,w\}\) gives
\[
           s+\frac{b^2}{s}+t+\frac{c^2}{t}\le1.
\]
If \(s=0\) then \(b=0\), and the first two terms are taken to be
zero.  The corresponding convention applies when \(t=0\).
Consequently the base on \(v,w\) is the disk
\(P=\{(t,c):(t-1/2)^2+c^2\le1/4\}\).  The scale of the other disk
above \(q=(t,c)\) is
\[
 W(t,c)=
 \begin{cases}
     1-t-c^2/t,& t>0,\\
     1,&(t,c)=(0,0).
 \end{cases}
\]
In particular, \(W\) vanishes on the entire circle except at the
mark, where the whole edge disk is present
(Figure~\ref{forest:fig}).  This discontinuity is the reason for
working with chord translations that only require continuity of
their speeds in the interior.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[font=\small,line join=round]
 \definecolor{edgeink}{RGB}{35,90,135}
 \definecolor{baseink}{RGB}{142,62,30}
 \begin{scope}[shift={(0,0)}]
  \draw[edgeink,line width=1pt] (-1.1,0) -- (0,1.05);
  \draw[baseink,line width=1pt] (0,1.05) -- (1.1,0);
  \fill[edgeink] (-1.1,0) circle (1.7pt) node[below] {$u$};
  \fill[baseink] (1.1,0) circle (1.7pt) node[below] {$w$};
  \fill (0,1.05) circle (1.7pt) node[above] {$v$};
  \node at (0,-.85) {$u$ is a leaf};
 \end{scope}
 \begin{scope}[shift={(2.75,0)}]
  \draw[baseink,fill=baseink!6] (1.3,0) circle (1.3);
  \draw[baseink!65,densely dotted] (.975,0) circle (.975);
  \draw[baseink,dashed] (.585,0) circle (.585);
  \draw[baseink!65,densely dotted] (.26,0) circle (.26);
  \draw[gray!70,->] (0,0)--(2.87,0) node[right,black] {$t$};
  \draw[gray!70,->] (0,-1.37)--(0,1.42) node[above,black] {$c$};
  \coordinate (a) at (0,0);
  \coordinate (p) at (2.34,.78);
  \coordinate (q) at (1.053,.351);
  \draw[thin] (a) -- (q);
  \draw[baseink,line width=1.1pt] (q) -- (p);
  \fill (a) circle (1.6pt) node[left] {$a$};
  \fill (q) circle (1.5pt) node[above left,inner sep=1pt] {$q$};
  \fill (p) circle (1.5pt) node[above right] {$p$};
  \node[baseink] at (1.9,-.78) {$P$};
 \end{scope}
 \begin{scope}[shift={(6.65,0)}]
  \draw[edgeink,densely dashed] (1.3,0) circle (1.3);
  \draw[edgeink,fill=edgeink!9] (.715,0) circle (.715);
  \draw[gray!70,->] (0,0)--(2.87,0) node[right,black] {$s$};
  \draw[gray!70,->] (0,-1.37)--(0,1.42) node[above,black] {$b$};
  \fill (0,0) circle (1.6pt) node[left] {$0$};
  \node[edgeink] at (.715,-.26) {$W(q)T$};
  \node[edgeink] at (1.93,.54) {$T$};
 \end{scope}
\end{tikzpicture}
\caption{The shared diagonal ray meets the trace-one plane at
\(E_{vv}\), marked \(a\) in the disk \(P\) on \(v,w\) and \(0\) in
the edge disk \(T\) on \(u,v\). For \(0<\lambda<1\) the disk
\(\{W\ge\lambda\}=(1-\lambda)P+\lambda a\) is internally tangent
to \(P\) at \(a\). The coordinate panels use the same scale. Here
\(p=(0.9,0.3)\) and \(q=0.45p\), so the dashed circle through \(q\)
bounds \(\{W\ge0.55\}\). The shaded fibre at right is \(0.55T\).}
\label{forest:fig}
\end{figure}

\section{From a marked ellipsoid to successive pyramids}
\label{sec:attachment}

Write \(\Pi^h B\) for the \(h\)-fold pyramid over a body \(B\),
where \(\Pi^0 B=B\).  If \(B\subset\R^j\), one realization is
\begin{equation}\label{forest:pyr}
 \Pi^h B=\{(w x,t):x\in B,\quad t\in\R^h,\quad
                    t_i\ge0,\quad w=1-\textstyle\sum_i t_i\ge0\}.
\end{equation}
The apices are the \(h\) coordinate vectors in the second factor.
Any choice of successive apices outside the preceding affine spans
gives an affinely equivalent body.

\begin{theorem}[Marked ellipsoid attachment]\label{thm:attach}
Let \(P\subset\R^b\) be a convex body, \(a\in P\), and
\(T\subset\R^m\) an ellipsoid containing \(0\), where \(m\ge2\).
Allow \(b=0\) and either mark on the boundary.  For any integer
\(h\ge0\), real \(k\ge1\) and integer \(N\ge b+m+h+1\),
\[
 C_{\Pi^h A(P,a,T),k}(N)<C_{\Pi^{h+m}P,k}(N).
\]
\end{theorem}

Keeping the \(h\) apices in this statement lets us remove the
leaves one at a time.  In particular we will always sample in
the original dimension.  The proof has two steps.  We maximize
over the position of the mark in the attached body so that we can
apply Steiner symmetrization.  We then compare with a simplex by a
single movement on which the inequality is strict.

\subsection{Convexity along parallel chords}

Fix a unit vector \(e\) in \(\R^j\) and let \(\pi\) denote orthogonal
projection onto \(e^\perp\).  A parallel chord movement of \(B\)
translates its chords by
\begin{equation}\label{forest:movement}
 B_t=\{x+t\gamma(\pi x)e:x\in B\}.
\end{equation}
We take \(t\) in a nondegenerate compact interval containing zero.
The speed \(\gamma\) is bounded and Borel on \(\pi B\), continuous
in its relative interior, and each \(B_t\) must be a convex body.
The projection and chord lengths are fixed, so the volume is fixed
and the translation carries uniform measure on \(B\) to uniform
measure on \(B_t\).

We use the moment convexity of Campi, Colesanti and Gronchi
\cite[Theorem~3.1]{CCG}.  We give the argument to specify the
regularity needed for the lifts in \eqref{forest:fibre}.
Throughout, nonaffinity of a speed refers to its restriction to
the relative interior of its domain.

\begin{lemma}\label{forest:convex}
For \(N\ge j+1\) and \(k\ge1\), \(C_{B_t,k}(N)\) is convex in \(t\).
It is strictly convex if \(\gamma\) is nonaffine.
\end{lemma}

\begin{proof}
Couple the \(N\) samples by translating the same points of \(B\).
Write them as \(x_i+s_i e\) with \(x_i\in e^\perp\).
For a point \(x\in\conv\{x_1,\ldots,x_N\}\), the heights in the
sample hull above \(x\) form the range of
\[
  \sum_i \lambda_i(s_i+t\gamma(x_i)),\qquad
  \lambda_i\ge0,\quad \sum_i\lambda_i=1,\quad
  \sum_i\lambda_i x_i=x .
\]
Its upper endpoint is a maximum of affine functions of \(t\),
and the lower endpoint is a minimum.  The difference is convex.
Integration over the fixed projection proves convexity of the
sample volume.  Raising to the power \(k\) preserves convexity,
as does averaging.  The denominator is constant.

For strictness, fix any two times \(t_1<t_2\) and an intermediate
time \(t_0\).  Regard the samples at \(t_0\) as the initial samples.
The new time parameter is \(t-t_0\), with the same speed.
If \(\gamma\) were locally affine everywhere in the interior of
\(\pi B\), agreement on overlapping open balls and connectedness
would make it affine there.  Choose a point where local affinity
fails.  It is the projection of an interior point of \(B_{t_0}\).
Indeed, projecting the interior of a convex body gives the interior
of its projection, as one sees by extending a segment from a
projected interior point and then taking a strict convex combination.

Thus there is an open ball \(U\) about the chosen projection and
an interval of heights above \(U\) forming an open cylinder in
\(B_{t_0}\).  Nonaffinity on \(U\) gives \(j+1\) points \(x_i\)
there such that
\[
        (x_i,\gamma(x_i)),\qquad 1\le i\le j+1,
\]
are affinely independent.  To see this, interpolate the speed
affinely at \(j\) affinely independent points of \(U\) and choose
a further point where the interpolation fails.  Take the same
height in the cylinder for all these points and repeat the last
point if \(N>j+1\).  At \(t_0\) the hull has zero volume.  At each
endpoint the heights are a common constant plus
\((t_i-t_0)\gamma(x)\), with \(i=1,2\), so both endpoint hulls
have positive volume.  This gives a strict convexity inequality
for that configuration.  The heights depend continuously on the
samples inside the cylinder, and the volume of a finite convex
hull is continuous in its vertices.  Hence strictness persists on
an open set of configurations of positive probability, as required.
\end{proof}

The functional \(B\mapsto C_{B,k}(N)\) is affine invariant and
continuous for Hausdorff convergence to a body of the same
dimension.  For the latter assertion, integrate the \(k\)-th power
of the sample volume over \(B^N\) and divide by \(|B|^{N+k}\).
The domains of integration converge in indicator functions almost
everywhere, since a convex body's boundary has measure zero, and
all lie in a fixed bounded set.

\begin{lemma}\label{forest:liftpyr}
For bodies \(B\) of dimension \(j\), the functional
\[
 J_h(B)=C_{\Pi^h B,k}(N),\qquad N\ge j+h+1,\quad k\ge1,
\]
is continuous, affine invariant and convex on parallel chord
movements.  It is strictly convex for nonaffine speeds.
\end{lemma}

\begin{proof}
An affine map \(x\mapsto Lx+c\) on the base extends in
\eqref{forest:pyr} to \((y,t)\mapsto(Ly+wc,t)\), fixing the apices.
Matching points at equal apex weights bounds the Hausdorff distance
between two pyramids by the Hausdorff distance between their bases.  A
movement of the base in direction \(e\) moves the pyramid in
direction \((e,0)\) with speed
\[
       w\gamma(y_\perp/w)\quad(w>0),\qquad 0\quad(w=0),
\]
where \(y_\perp=\pi y\).  The formula gives the prescribed chords
by scaling each copy of \(B\).  For \(h>0\) an interior projected
point has \(t_i>0\), \(w>0\) and \(y_\perp/w\) interior to \(\pi B\).
Thus the speed has the required regularity.  Restricting it to a
single such \(t\) shows that a nonaffine base speed remains
nonaffine.  Apply Lemma~\ref{forest:convex}, which also gives
the case \(h=0\) directly.
\end{proof}

\subsection{Maximizing over the mark}

Keep the base, its mark and the parameters of Theorem~\ref{thm:attach}
fixed.  For any \(m\)-dimensional body \(T\) containing the origin put
\[
        F(T)=J_h(A(P,a,T)).
\]
A linear isomorphism of \(T\) acts in the second factor alone,
so \(F\) is invariant under invertible linear maps.  Matching
fibres above the same \(q\) in \eqref{forest:fibre} gives
\[
 d_{\rm H}(A(P,a,T),A(P,a,T'))\le d_{\rm H}(T,T'),
\]
where \(d_{\rm H}\) denotes Hausdorff distance.  Thus \(F\) is
continuous.  For an unmarked \(m\)-dimensional body \(B\) put
\begin{equation}\label{forest:envelope}
             G(B)=\max_{z\in B}F(B-z).
\end{equation}
The maximum exists by compactness.  The function \(G\) is affine
invariant, since a translation cancels in \(B-z\) and the linear
part preserves \(F\).  It is continuous as well.  Under Hausdorff
convergence, limit points of maximizing marks give the upper bound
for the limit superior, and approximating a maximizing mark of the
limit body gives the lower bound for the limit inferior.

\begin{lemma}\label{forest:mark}
The functional \(G\) is convex on parallel chord movements, strictly
so for nonaffine speeds.  For any \(m\)-simplex \(S\),
\[
             G(S)=C_{\Pi^{h+m}P,k}(N).
\]
\end{lemma}

\begin{proof}
First let \(T_t\) move as in \eqref{forest:movement} in \(\R^m\),
with \(0\in T_t\) throughout.  Over \(q\in P\) its attachment
has fibre \(W(q)T_t\).  It follows that the attachment itself moves
in direction \((0,e)\), with speed at projected coordinates
\((q,x_\perp)\) equal to
\begin{equation}\label{forest:speed}
 \begin{cases}
  W(q)\gamma(x_\perp/W(q)), & W(q)>0,\\
  0, & W(q)=0.
 \end{cases}
\end{equation}
The speed is bounded and Borel.  For an interior projected point,
\(q\) is interior to \(P\) and \(x_\perp/W(q)\) is interior to
\(\pi T_0\), so the displayed speed is continuous there.  Conversely
these two interior conditions give interior points of the projection
by positivity and continuity of \(W\) near \(q\).  Fixing any one
such \(q\) shows that nonaffinity is preserved.  These arguments
also apply to a point base with \(W=1\).  Lemma~\ref{forest:liftpyr}
now gives convexity of \(F(T_t)\) and strictness for nonaffine speeds.

For a movement \(B_t\) with no mark prescribed, follow each
\(z\in B_0\) to \(z_t=z+t\gamma(\pi z)e\).  Then \(B_t-z_t\)
contains the origin for every \(t\).  Its speed at \(x_\perp\)
is
\[
         \gamma(x_\perp+\pi z)-\gamma(\pi z).
\]
In particular, a nonaffine speed stays nonaffine.  As \(z\) ranges
over \(B_0\), \(z_t\) ranges over \(B_t\).  Hence \(G(B_t)\) is the
maximum over a fixed index set of convex functions \(F(B_t-z_t)\).
For strictness choose the mark attaining the maximum at the
intermediate time.  The strict inequality for its path bounds
this maximum by strictly less than the corresponding combination
of the endpoint maxima.

Finally, moving a mark \(z\) on a segment in \(S\) translates
\(S-z\) at constant speed while keeping \(0\) in the body.  Thus
\(F(S-z)\) is convex in \(z\), and its maximum is attained at a
vertex.  With that vertex at \(0\), the remaining \(m\) vertices
are linearly independent.  In the attachment the vertex at the
mark already belongs to \(P\), and the others supply \(m\)
successive apices.  This proves the formula for \(G(S)\).
\end{proof}

\subsection{The strict comparison}

We recall the Steiner argument for the minimum of a chord-convex
functional \cite[\S3]{CG}.  Here a compact minimization proves the
part we need without any regularity assumption on boundary speeds.

\begin{lemma}\label{forest:steiner}
For an ellipsoid \(T\) and an \(m\)-simplex \(S\), \(m\ge2\),
one has \(G(T)<G(S)\).
\end{lemma}

\begin{proof}
For a direction \(e\), let the chords of \(B\) have height intervals
\([f(x),g(x)]\), where \(x\in\pi B\).  The lower endpoint is convex,
the upper endpoint concave.  They are bounded and Borel, and
continuous on the interior.  Translate by speed \(-f(x)-g(x)\)
for \(0\le t\le1\).  The new intervals have endpoints
\[
     (1-t)f-tg,\qquad (1-t)g-tf.
\]
The first is convex and lower semicontinuous, the second concave
and upper semicontinuous, so the moving sets are convex bodies.
The endpoint body at \(t=1\) is the reflection of \(B\) across
\(e^\perp\).  At \(t=1/2\) we obtain the Steiner symmetral \(S_eB\),
in which all chord midpoints lie in \(e^\perp\).  Affine invariance
and Lemma~\ref{forest:mark} give
\begin{equation}\label{forest:steineq}
    G(S_eB)\le G(B),
\end{equation}
strictly if \(f+g\) is nonaffine.

We first show that \(G\) on any ball is no larger than \(G(B)\).
Among bodies of volume \(|B|\) contained in a closed ball about
zero large enough to contain \(B\), minimize \(G\), and among
minimizers minimize \(\int |x|^2\,dx\) over the body.
Both minima exist by Hausdorff compactness and continuity.  Indeed,
support functions of convex sets in a fixed ball are uniformly
bounded and equicontinuous on the sphere.  A uniformly convergent
subsequence gives a Hausdorff limit, and volume continuity keeps
its interior nonempty.  Steiner symmetrization in any direction
stays within the bounding ball, since its own chords are centered.
It preserves volume and by \eqref{forest:steineq} preserves
minimality of \(G\).  On each chord of length \(\ell\) with
midpoint height \(c\), centering lowers the integral of squared
norm by \(\ell c^2\).  Thus the minimizing body's midpoints have
height zero on almost all chords, and by continuity on every
interior chord.  Taking closures shows reflection symmetry about
\(e^\perp\).  Since this holds for every \(e\), the minimizer is
a ball about zero.  All ellipsoids have the same \(G\) by affine
invariance.

Now choose \(e\) parallel to no edge of \(S\).  If \(f+g\) agreed
with an affine function \(l\) on the interior of \(\pi S\), then
\[
          x+se\longmapsto x+(l(x)-s)e,\qquad x\in e^\perp,
\]
would be an affine automorphism of \(S\).  Indeed, the map reverses
the interior chords and hence preserves the full simplex by
closure.  It moves points only parallel to \(e\).  It must permute
the vertices, and it cannot fix every vertex since it reverses
the direction \(e\).  A vertex and its distinct image would give
an edge parallel to \(e\), a contradiction.  Thus the inequality
in \eqref{forest:steineq} is strict at \(S\).  The ball minimum
gives
\[
                 G(T)\le G(S_eS)<G(S).\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:attach}]
With the prescribed mark of \(T\), its value \(F(T)\) is at most
\(G(T)\).  Apply Lemma~\ref{forest:steiner} and then the simplex
identity of Lemma~\ref{forest:mark}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:forestintro}]
Fix \(N\ge d+1\) and \(k\ge1\).  Start with the given forest and
\(h=0\).  At each stage the body to be compared has the form
\(\Pi^h K_G\), with \(h+\dim K_G=d\).  Whenever the forest has
an edge, a component with an edge has a leaf.  By
Lemma~\ref{forest:leaf} and \eqref{forest:ball}, the section \(K_G\)
is a marked ellipsoid attachment to the section \(K_{G'}\) remaining
after deletion of that leaf.  Theorem~\ref{thm:attach} gives
\[
 C_{\Pi^h K_G,k}(N)< C_{\Pi^{h+1+\beta}K_{G'},k}(N).
\]
Thus each deletion increases \(h\) by \(1+\beta\), exactly the
dimension lost from the matrix section.

An isolated vertex represents an independent nonnegative diagonal
coordinate and hence, if removed, contributes one ordinary
pyramid.  Equivalently we may retain all isolated vertices until
there are no edges left.  The last section then consists of
nonnegative diagonal coordinates with a positive weighted sum
equal to one.  It is a simplex, possibly a point, and every
successive pyramid over it is a simplex.  In dimension zero we
use the convention that a point has volume one.  There is a
strict inequality at the first deletion whenever the original
forest has an edge, and equality when it has none.
\end{proof}

\section{Questions on small matrix sections}
The compound Poisson calculation gives an identity in every dimension.
In the smallest complex matrix example its first transform moment is
already strictly smaller than the simplex value. Between a cost
comparison and a hull comparison, however, lies the passage from
exponential sublevels to actual retained means. Our control of that
passage uses increasing dimension. Can one instead compare retained
means directly, at every mass, on the trace-one positive semidefinite
matrices of a fixed size \(r\ge3\)?

There is a second question on the graph side. Take a real symmetric
matrix whose allowed off-diagonal entries form a tree together with
one triangle attached at a single vertex. Does the strict comparison
for the expected volume still hold at \(N=d+1\)? Removing a leaf gives an upper bound by an iterated pyramid, so in this
case it suffices to compare pyramids over the trace-one three-by-three
real positive semidefinite base with the simplex. After \(\ell\) real leaf removals it suffices to compare \(N=6+2\ell\) points on the \(2\ell\)-fold pyramid over this base. Already \(\ell=0\) asks whether six points in the real trace-one base of size three satisfy the strict comparison. The dimension of the nonisolated matrix block stays six as \(\ell\) grows. The proportional-dimension hypothesis alone therefore gives no cutoff for this family. Another approach would cut off the triangle at its common
diagonal ray; the attached section would be marked at a rank-one
point. Its boundary contains line segments in proper faces, and the
ellipsoid comparison used for a single edge does not give the
required upper bound for that attachment.

\section*{AI statement}
GPT-6, Claude Opus~5.5, Gemini Carbon and Gemini Neon assisted with the proofs, exposition and review.
The author takes full responsibility for all mathematical results and the contents of this manuscript.

\end{document}